\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The complexity of consistent local inference},pdfauthor={Sebastian Ben Daniel}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\post}{\operatorname{post}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\tow}{\operatorname{tow}}
\title{The complexity of consistent local inference}
\author{Sebastian Ben Daniel\\ \small Ben-Gurion University of the Negev\\ \small \texttt{sebastia@post.bgu.ac.il}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
Every vertex of an infinite path or grid sees a random input and private randomness within distance $r$. All vertices apply the same rule to what they see, and their outputs must satisfy a constraint on every edge. How small can the probability of a violated edge be?

For the path we consider nearest-neighbor constraints that can be satisfied on every finite input word of positive probability, with an input from a stationary irreducible finite hidden Markov source. We show that the least error is either of order $1/r$ or at most $Ce^{-cr}$. The second case occurs exactly if some measurable translation-equivariant rule satisfies all constraints almost surely. A finite criterion separates the cases. Another one tells whether there is such a rule that looks only a finite random distance, and the two criteria can disagree. Both are decidable if the transition probabilities are rational. On a finite path with $N$ vertices and free endpoints, success probability $1-1/N$ therefore needs radius $O(\log^*N)$, $\Theta(\log N)$ or $\Theta(N)$.

For one problem on $\Z^d$ we find the error more precisely. Independent signs with mean $b$ have to be recovered, up to a global change of sign, from their products along edges. We determine the least error up to factors that depend only on $d$, uniformly in $r$ and $0\le b<1$.
\end{abstract}

\section{Introduction}
Imagine an infinite line of people, each wearing a hidden red or blue hat. They can see which neighboring pairs have matching colors. Each person has to name a color such that every announced pair agrees with the observed match or mismatch. It does not matter if all colors are reversed. Each person sees only the observations within distance $r$ and has private randomness, and all use the same rule. If the hats are independent fair coins, the smallest possible fraction of violated edges is of order $1/r$. With any fixed nonzero bias it is exponentially small. Every finite observation is possible under both laws, so the difference comes only from the probabilities.

An individual may have several legal answers. What matters is whether decisions made far apart can be extended through the unseen region between them. This leads to two different questions. The first is about compatibility. Can the same local decision be repeated with every intervening input that the source permits? The second is about inference. Can an observer recognize when the decision is safe? A finite observation may certify this, or longer and longer observations may only make it very likely. These two cases differ already for the hats.

\subsection{Paths}
A finite stationary irreducible Markov chain has hidden states $S_i\in H$, $i\in\Z$, and emits a symbol $X_i\in\Sigma$ on the edge from $i$ to $i+1$. Write $P_x(s,t)$ for the probability of emitting $x$ and moving to $t$ given $S_i=s$, and $P_w$ for the corresponding matrix product for a word $w$. A word is \emph{supported} if $P_w\ne0$. The chain may be periodic.

Fix a finite output set $Q$ and relations $R_x\subseteq Q^2$. The edge at $i$ requires $(Y_i,Y_{i+1})\in R_{X_i}$. Relations are multiplied in reading order, so $(a,b)\in R_w$ means that there is a legal path from $a$ to $b$ along $w$. We assume that the task is \emph{feasible}, that is, $R_w\ne\varnothing$ for all supported $w$. Otherwise some word of positive probability forces an error that is bounded below.

A \emph{radius-$r$ rule} computes $Y_0$ from $X_{[-r,r)}$ and iid uniform private marks $U_{[-r,r]}$, which are independent of the source. Every vertex applies the same measurable function. Let
\[
 D_r=\inf\PP\{(Y_0,Y_1)\notin R_{X_0}\}
\]
over radius-$r$ rules. An \emph{exact} rule is translation-equivariant and satisfies all edges almost surely. A \emph{measurable} rule may look at the whole configuration. A \emph{finitary} rule determines each output after an almost surely finite radius that can be recognized locally. Probabilities are over the source and the marks.

\begin{theorem}\label{thm:path}
Consider a feasible task on the path as above. Write $\tow(j)$ for a tower of twos of height $j$, rounding heights down. The first condition in the following list that applies determines the error for all large $r$. The constants may depend on the task and the source.
\begin{center}\small
\begin{tabular}{@{}p{.43\linewidth}p{.22\linewidth}p{.20\linewidth}@{}}
\toprule
Condition & Error & Exact rule\\
\midrule
Compatible labels for all contexts, \eqref{eq:all} & $D_r\le1/\tow(cr)$ & finitary\\
A finite word certifies a label, \eqref{eq:word} & $D_r=e^{-\Theta(r)}$ & finitary\\
Posterior supports certify a label, \eqref{eq:occ}--\eqref{eq:bridge} & $D_r=e^{-\Theta(r)}$ & measurable only\\
None of these & $D_r=\Theta(1/r)$ & none\\
\bottomrule
\end{tabular}
\end{center}
Each condition is decidable for rational transition probabilities. In particular, $\liminf_{r\to\infty}rD_r=0$ if and only if there is an exact measurable rule.
\end{theorem}
The first row includes the case of zero error at some fixed radius. We do not claim a bound on the running time of the decision procedure. The main point is that a small local error implies an exact rule. A small error alone gives no obvious compatible sequence of rules as the radius grows.

\paragraph{Finite paths.}
Consider a segment with $N$ vertices of the stationary process, and ask that all edges are correct with probability at least $1-1/N$. The vertices know the orientation and $N$, they have private randomness and no identifiers, and the endpoints are free. Then the required radius is $O(\log^*N)$ in the first row, $\Theta(\log N)$ in the second and third, and $\Theta(N)$ in the last.

For the upper bounds run a radius-$r$ rule at every vertex at distance at least $r$ from the ends. At each end use the output of the nearest such vertex and fill in the rest canonically, with a default on failure. This takes radius at most $2r+O(1)$. In the first three rows our rules agree with an exact rule at a given vertex up to an error with the stated bound. By a union bound all interior decisions agree with it, and then the ends can be filled in. For the lower bounds, a radius below $N/4$ induces the same local rule on all interior views, and an interior edge has error at least $D_r$. Seeing the whole path always suffices.

\subsection{Signs on grids}
Give each $v\in\Z^d$ an independent hidden sign $Z_v$ with $\E Z_v=b$, where $0\le b<1$. On each nearest-neighbor edge we observe $X_{uv}=Z_uZ_v$. The output signs have to satisfy $Y_uY_v=X_{uv}$. A radius-$r$ rule sees the edges inside the cube $v+[-r,r]^d$ and the private marks there. Let $D_{r,d}(b)$ be the least error, averaged over the $d$ coordinate directions.

\begin{theorem}\label{thm:grid}
Let $n=2r+1$, $m=n^d$ and $\lambda=\min\{1,n^{-1}+b^2n^{d-1}\}$. Uniformly in $r\ge0$ and $0\le b<1$,
\begin{equation}\label{eq:grid}
 D_{r,d}(b)\ \asymp_d\ \lambda\,\frac{(1-b^2)^{(m+1)/2}}{1+b\sqrt m},
\end{equation}
where the implied constants depend only on $d$.
\end{theorem}
Up to universal constants the second factor is the probability that the majority of $m$ true signs is negative, which is the error of choosing one orientation in one cube. The factor $\lambda$ is the rate at which neighboring views meet a new ambiguity. At $b=0$ the error is of order $1/n$ in every dimension. For fixed $0<b<1$ its exponent is $-\frac12\log(1-b^2)$ per observed vertex. The behavior first changes when $b^2m$ is of order one. For $d\ge2$ there is a second change when $b^2n^{d-1}$ is of order one, because one step replaces a whole face of the cube. For $d=1$ the formula simplifies to
\[
 D_{r,1}(b)\asymp\frac{1+b\sqrt n}{n}\,(1-b^2)^{r+1}.
\]

\subsection{Related work}
Balliu, Brandt, Chang, Olivetti, Rabie and Suomela \cite{paths} show that the worst-case complexity of local problems with inputs on paths is decidable. Greb\'ik and Rozho\v n \cite{grpath} classify such problems from the perspective of descriptive combinatorics. Their rules have to succeed for every fixed input \cite[Definition~4.9]{grpath}, while here the input has a given law and may be exceptionally bad with small probability. Our proofs use exponentially good tests for hidden Markov chains by Kiefer and Sistla \cite{ks}, the decision procedure of Chen and Kiefer \cite{ck} and the finitary colorings of Holroyd, Schramm and Wilson \cite{hsw}. The task of recovering signs from equality observations is related to the codings studied by Meyerovitch and Spinka \cite{ms}. Abbe, Massouli\'e, Montanari, Sly and Srivastava \cite{abbe} study the recovery of group elements on grids from noisy relative measurements. Here the relative observations are exact, and the objective is the local error.

\section{A finite criterion using the infinite past}\label{sec:criterion}
Define the random supports
\[
 F_i=\supp\mathcal L(S_i\mid X_{(-\infty,i)}),\qquad B_i=\supp\mathcal L(S_i\mid X_{[i,\infty)}).
\]
These are the hidden states that have positive posterior probability after one half of the observation. The actual state $S_i$ belongs to both almost surely.

\begin{definition}\label{def:posterior}
The \emph{posterior criterion} holds if there are $h\ge0$, words $u,v$ of length $h$, sets $F,B\subseteq H$ and $q\in Q$ with
\begin{equation}\label{eq:occ}
 \PP\{X_{[-h,0)}=u,\ X_{[0,h)}=v,\ F_h=F,\ B_{-h}=B\}>0,
\end{equation}
such that for every nonempty $w$ with $P_w(s,t)>0$ for some $s\in F$ and $t\in B$
\begin{equation}\label{eq:bridge}
 (q,q)\in R_vR_wR_u .
\end{equation}
\end{definition}
Read \eqref{eq:bridge} from the center of one occurrence of $u|v$ to the center of a later one. The first occurrence gives the set $F$ of possible departure states on its right, the second the set $B$ of possible arrival states on its left. Every word that can occur between them must allow a path between the two labels. Sections~\ref{sec:construct} and~\ref{sec:obstruct} show that the criterion characterizes the existence of an exact measurable rule.

\paragraph{The supports can be estimated exponentially well.}
For $A\subseteq H$ let $\post_x(A)=\{t:P_x(s,t)>0\text{ for some }s\in A\}$, and define $\pre_x$ by reversing the relation. By Bayes' rule, almost surely
\begin{equation}\label{eq:update}
 F_{i+1}=\post_{X_i}(F_i),\qquad B_i=\pre_{X_i}(B_{i+1}).
\end{equation}
So $(S_i,F_i)$ is a finite Markov chain that emits the symbols on its edges. In reverse time, start it conditionally on a particular value of $F_i$ and read the past symbols backwards. The laws obtained for distinct values of $F_i$ of positive probability are mutually singular, since the whole past determines $F_i$. Two mutually singular laws of observations from finite hidden Markov chains can be distinguished from $l$ symbols with both errors at most $Ce^{-cl}$ \cite[Theorem~5]{ks}. Emissions on edges and a random initial state fit this theorem by adding an initial step and storing a transition as a state. Run the finitely many pairwise tests and choose a value that wins all its comparisons, with an arbitrary choice if there is none. This gives an estimator of $F_i$ from $l$ past symbols with error $C'e^{-c'l}$. By reversing time the same holds for $B_i$ and future symbols. What makes this work is that the support has a finite update rule, even if the posterior distribution takes infinitely many values.

\begin{example}
If the chain has one state and all letters are possible, then $F=B=H$ always. The criterion asks for $u,v$ and $q$ such that $q$ can return to itself through $vwu$ for every nonempty $w$. Here the observation alone certifies the decision.
\end{example}
\begin{example}\label{ex:hats}
For the hats let $S_i$ be the signs and $X_i=S_iS_{i+1}$, and require $Y_iY_{i+1}=X_i$. If the signs are fair, each half-line leaves both signs at its end possible, since reversing all signs preserves the law. There are words of either product between them, so \eqref{eq:bridge} fails. If the signs are positively biased, the past determines the sign at its end almost surely. Indeed, just two sign sequences agree with the past observations, and by the law of large numbers only one of them has a positive mean. The same holds for the future. So $h=0$, $F=B=\{+1\}$ and $q=+1$ satisfy the criterion. But every finite word can still be followed by words of either product, so the criterion \eqref{eq:word} for finitary rules fails. Compare the discussion before Lemma~3.5 in \cite{ms}.
\end{example}

\section{Constructing consistent decisions}\label{sec:construct}
Suppose that the posterior criterion holds. We construct an exact measurable rule and local rules with exponentially small error.

\paragraph{The joint process.}
The triple $(S_i,F_i,B_i)$ with the emitted symbols is a stationary finite Markov chain. Given $S_i$, the hidden and observed histories on the two sides are independent. This remains true if we also condition on $F_i$ and $B_i$, since each depends on one side only. Given the triple at $i$, the rule \eqref{eq:update} reconstructs all sets on the left from the left history and all sets on the right from the right history. This gives the Markov property. The process is a translation-equivariant function of the ergodic source, so it is ergodic, and its states of positive probability form one recurrent class.

\paragraph{Selecting sites.}
Call a site eligible if the translate of the event in \eqref{eq:occ} occurs there. Select an eligible site if its private mark is strictly smaller than all other marks within distance $2h$. Any two selected sites have distance at least $2h+1$, so the word between their contexts is nonempty.

The probability that an interval of length $l$ contains no selected site is at most $Ce^{-cl}$. Indeed, from each state of the joint chain the pattern in \eqref{eq:occ} can be reached and realized in a bounded number of steps with positive probability. So in a trial interval of fixed length, with enough space on both sides for the comparison of marks, some site is eligible with probability bounded below uniformly in the initial state. The comparison of marks is independent and succeeds with probability $1/(4h+1)$. Now use disjoint trial intervals. This also covers periodic chains.

\paragraph{Filling the gaps.}
Put $q$ at each selected site. Between two consecutive selected sites, the hidden states at the inner ends of the two contexts belong to $F$ and $B$. So \eqref{eq:bridge} allows a filling. Use the lexicographically first one. Almost surely there are selected sites on both sides of every vertex, and this defines an exact measurable rule.

\paragraph{Local rules.}
A vertex searches for the nearest selected sites on its two sides within distance $\lfloor r/3\rfloor$, where it may be selected itself. It tests eligibility with the exact finite context and estimates of the two supports from $\lfloor r/3\rfloor$ symbols. For large $r$ all data lie within radius $r$. If the search or the filling fails, it outputs a default label. The output differs from that of the exact rule only if a selected site is too far or one of $O(r)$ estimates is wrong. So this has probability at most $Ce^{-cr}+C'r\,e^{-c'r}$. An edge can be violated only if one of its endpoints disagrees with the exact rule. This proves $D_r\le C''e^{-c''r}$.

This rule need not be finitary. On every finite scale the estimates can be wrong with positive probability, and a very reliable guess does not certify that the observation determines the answer.

\section{An obstruction with two endpoints}\label{sec:obstruct}
Now suppose that the posterior criterion fails. We show that $D_r\ge c/r$ and that there is no exact measurable rule.

Fix a radius-$r$ rule. Group the outcomes at a vertex by
\[
 (R_u,R_v,Y_0,F_r,B_{-r}),\qquad u=X_{[-r,0)},\quad v=X_{[0,r)}.
\]
If $\mathcal M$ is the finite monoid generated by the output relations, there are at most $|\mathcal M|^2|Q|4^{|H|}$ groups. Let $\alpha$ be the reciprocal of this number. Some group $(L,T,q,F,B)$ has probability at least $\alpha$. An actual pair of words in this group satisfies \eqref{eq:occ} with $h=r$. Since the criterion fails, there are $s\in F$, $t\in B$ and a nonempty word $w$ with
\[
 P_w(s,t)>0,\qquad(q,q)\notin TR_wL .
\]
The existence of such $w$ depends only on $(L,T,q,F,B)$, and there are finitely many such tuples. So we may choose $|w|\le K$ with $K$ independent of $r$ and of the rule.

\paragraph{Joining two likely events.}
At the vertex $0$ consider the event $E_-$ that $R_v=T$, $Y_0=q$ and $F_r=F$. At the vertex $j=2r+|w|$ consider the event $E_+$ that the word $u'=X_{[j-r,j)}$ has $R_{u'}=L$, and that $Y_j=q$ and $B_{j-r}=B$. Both have probability at least $\alpha$. Apart from private marks, $E_-$ depends only on the observations before $r$, and $E_+$ only on those after $j-r=r+|w|$. The marks that they use are disjoint.

The smallest positive value of the posterior distribution of $S_r$ given the past is positive almost surely. Choose $\tau>0$ such that it is below $\tau$ with probability less than $\alpha/2$, and similarly for the future. By stationarity $\tau$ does not depend on the position, and the private marks do not change the posteriors. Hence
\[
 \PP(E_-,S_r=s)\ge\tau\alpha/2,\qquad\PP(E_+,S_{j-r}=t)\ge\tau\alpha/2 .
\]
By the Markov property, both events occur with these states and with the word $w$ between them with probability
\[
 \PP(E_-,S_r=s)\,P_w(s,t)\,\frac{\PP(E_+,S_{j-r}=t)}{\PP(S_{j-r}=t)}\ \ge\ c_0>0 ,
\]
since positive values $P_w(s,t)$ with $|w|\le K$ are bounded below. In this event no legal path joins the two outputs. So one of the $j$ edges between them is violated, and $D_r\ge c_0/(2r+K)$.

\paragraph{Consequences.}
An exact measurable rule could be approximated in probability at the origin by local rules. For a good approximation the outputs at $0$ and $j$ would both agree with the exact rule with probability larger than $1-c_0$. This contradicts the last estimate.

Conversely, every feasible task has $D_r=O(1/r)$. Each vertex chooses the site of smallest mark within distance $a=\lfloor r/2\rfloor$ as its center, takes a canonical solution on the interval of radius $a$ about the center, and uses the label there. Adjacent vertices choose different centers with probability $1/(a+1)$, and otherwise their edge is legal.

\section{Finitary rules and bounded gaps}\label{sec:finitary}
Two stronger forms of compatibility depend only on which finite words have positive probability.

\paragraph{The finite-word criterion.}
It asks for a supported word $uv$ with $|u|=|v|=h$ and a label $q$ such that
\begin{equation}\label{eq:word}
 (q,q)\in R_vR_wR_u\qquad\text{for every nonempty }w\text{ for which }uv\,w\,uv\text{ is supported.}
\end{equation}
\begin{proposition}\label{prop:finitary}
There is an exact finitary rule if and only if the finite-word criterion holds.
\end{proposition}
\begin{proof}
If \eqref{eq:word} holds, use the construction of Section~\ref{sec:construct}, where a site is eligible if $u|v$ occurs there. The distance to the selected sites on both sides plus a fixed buffer is a valid stopping radius with an exponential tail.

Conversely, let an exact finitary rule be given. For some finite $h$ it stops within radius $h$ with positive probability, with a particular output $q$ on a particular context $u|v$. Given this context, a set of private marks of positive probability leads to this decision. Let $uv\,w\,uv$ be supported with $w$ nonempty. The mark sets of the two windows are disjoint, so with positive probability this word occurs and both windows give $q$. Since the rule is exact, \eqref{eq:word} follows.
\end{proof}

\paragraph{The all-context criterion.}
It asks for some $h$ and a label $a(u,v)$ for each supported word $uv$ with $|u|=|v|=h$, such that for all such contexts and every nonempty $w$ for which $uv\,w\,u'v'$ is supported
\begin{equation}\label{eq:all}
 \bigl(a(u,v),a(u',v')\bigr)\in R_vR_wR_{u'} .
\end{equation}
If it holds, select a maximal set of sites with mutual distances greater than $2h$. To do this equivariantly, take a finitary coloring with finitely many colors in which sites within distance $2h$ have different colors and whose coding radius has inverse-tower tails \cite[Corollary~10]{hsw}. Go through the colors in order and add every site that has no selected site within distance $2h$. For $h=0$ take all sites. Consecutive selected sites have distance at most $4h+1$. Label them by $a$ and fill the gaps as before. Each output needs the coloring only in a bounded neighborhood. Stopping this finitary rule at radius $r$ gives the first row of Theorem~\ref{thm:path}.

\paragraph{The lower bound without the all-context criterion.}
Fix a radius-$r$ rule and assign to each observation in a radius-$r$ window its most likely output over the marks. Since \eqref{eq:all} fails for $h=r$, two contexts and a nonempty word $w$ between them violate it. We may take $|w|\le K'$ with a fixed $K'$, because only the hidden transitions along $w$ and the relation $R_w$ matter. Let $\pi_*$ be the least stationary probability of a hidden state and $p_*$ the least positive probability of a transition with its symbol. The whole word occurs with probability at least $\pi_*p_*^{4r+K'}$. Given this word, both windows give their most likely outputs with probability at least $1/|Q|^2$, since their marks are disjoint. Then one of at most $2r+K'$ edges is violated, and $D_r\ge e^{-O(r)}$.

Together with Sections~\ref{sec:construct} and~\ref{sec:obstruct} this proves Theorem~\ref{thm:path} except for decidability. Note that a finitary rule is measurable, so \eqref{eq:word} implies the posterior criterion by Section~\ref{sec:obstruct}.

\begin{example}
Let the input be iid with two symbols, \emph{reset} and \emph{toggle}, both of positive probability. A reset requires the next label to be zero, and a toggle requires the label to change. A reset just before a site certifies the label zero there, so \eqref{eq:word} holds. Contexts that consist of toggles only can be joined by words of toggles of both parities, so \eqref{eq:all} fails. The task is in the second row.
\end{example}

\section{Deciding the three criteria}\label{sec:decide}
The conditioning on an infinite past in \eqref{eq:occ} might seem to exclude a finite test. The following procedure uses finite Markov chains and a decision procedure for mutual singularity. Let the transition probabilities be rational.

\paragraph{Candidates for the forward supports.}
Form the chain on pairs $(s,A)$ with $s\in A\subseteq H$, in which a transition from $s$ to $t$ with symbol $x$ leads to $(t,\post_x(A))$ with the original probability. Enumerate its closed irreducible classes with their stationary laws. The first coordinate has the prescribed stationary law, since the transition probabilities depend only on $s$.

For each class test whether the laws of the past observations, conditional on the different values of $A$ of positive probability, are pairwise mutually singular. These are finitely many tests whether two hidden Markov chains have total variation distance one, which can be decided in polynomial time \cite{ck}. Pairwise singularity means that $A$ is a measurable function of the past, since it takes finitely many values.

If a class passes the test, then $F_i\subseteq A_i$ almost surely, because $S_i\in A_i$ and $A_i$ is a function of the past. By \eqref{eq:update} and ergodicity the actual process $(S_i,F_i)$ is one of the classes, and it passes. In reverse time we get in the same way the candidates $C_i\supseteq B_i$ that are determined by the future.

\paragraph{Joint occurrence.}
Choose a forward and a backward class that pass. Both sets are functions of the same observations. For a fixed $uv$ consider the hidden paths that spell it. On the left draw $A_{-h}$ from its conditional law given $S_{-h}$, and on the right draw $C_h$ from its conditional law given $S_h$. Given the hidden segment and its symbols these draws are independent by the Markov property. Propagate $A$ forward and $C$ backward through $uv$. This shows which pairs $(A_h,C_{-h})$ have positive probability together with $uv$.

Test \eqref{eq:bridge} with these sets by finite reachability. If the test succeeds, the posterior criterion holds, because passing to the smaller true supports only removes words $w$, and some pair of true supports has positive probability in this event. Conversely, if the criterion holds, the test succeeds for the two actual classes.

\paragraph{Bounding the length of words.}
For each word keep its product in the finite monoid of pairs that consist of the hidden reachability relation and the output relation. The product determines whether the word is supported, how the sets are updated, and the outcome of all tests. Let $T_h$ be the set of products of words of length $h$. Then $T_0$ contains only the identity, and $T_{h+1}$ arises from $T_h$ by multiplication with the products of single letters. So it suffices to go through the sets $T_h$ until one of them occurs for the second time, and to test all pairs of products from each $T_h$ for \eqref{eq:occ}--\eqref{eq:word}. In \eqref{eq:all} one label for each supported pair of products is enough. Indeed, replacing the label of a context by that of a representative with the same products preserves all conditions, including those of a context with itself. There are finitely many such assignments for each $h$. This completes the proof of Theorem~\ref{thm:path}.

\section{The cost of one orientation}\label{sec:one}
We turn to Theorem~\ref{thm:grid}. In a connected cube the observations determine all signs up to a simultaneous reversal. Choosing the orientation with the positive majority is the maximum likelihood decision. Let $S$ be the sum of $m=2K+1$ independent signs with mean $b$.

\begin{lemma}\label{lem:majority}
Let $a_j=\PP(S=-2j-1)$ for $0\le j\le K$, and $e_m=\PP(S<0)$. With universal constants
\[
 a_0\asymp\frac{(1-b^2)^{(m+1)/2}}{\sqrt m},\qquad
 e_m\asymp a_0\min\{\sqrt m,1/b\}\asymp\frac{(1-b^2)^{(m+1)/2}}{1+b\sqrt m}.
\]
For $0\le j\le\min\{\sqrt m,1/b\}/16$ we have $a_j\asymp a_0$. Here $1/0=\infty$.
\end{lemma}
\begin{proof}
The first estimate is Stirling's formula. With $\tau=(1-b)/(1+b)$ we have
\[
 \frac{a_j}{a_{j-1}}=\tau\,\frac{K-j+1}{K+j+1},\qquad\text{so}\qquad \frac{a_j}{a_0}\le\exp\Bigl(-2bj-\frac{j(j+1)}m\Bigr).
\]
This gives the upper bound for $e_m=\sum_ja_j$. If $1\le j\le\min\{\sqrt m,1/b\}/16$, then $b\le1/16$, and summing the logarithms of the ratios loses at most $O(bj+j^2/m)=O(1)$. So $a_j\ge ca_0$ in this range, and the lower bound follows.
\end{proof}

\section{Sharing a decision and forcing a change}\label{sec:grid}
\begin{proof}[Proof of Theorem~\ref{thm:grid}, upper bound]
Put $a=\bigl\lfloor(8d)^{-1}/(n^{-1}+b^2n^{d-1})\bigr\rfloor$, so $0\le a\le r$. Each vertex $v$ chooses as its center $c$ the site of smallest mark in $v+[-a,a]^d$. It uses the orientation with positive majority in the cube of radius $r-a$ about $c$, and transports the sign of $c$ to $v$ by multiplying the observations along a path in its view.

Adjacent sites choose different centers with probability $1/(a+1)=O_d(\lambda)$, by comparing the symmetric difference and the union of their cubes. If the centers are equal, the edge is satisfied. Given that they are different, the signs still have their original law, so the edge is violated with conditional probability at most $2e_{m'}$ with $m'=(n-2a)^d$. Here $m'\asymp_dm$. If $a>0$, then $b^2\le1/8$ and $b^2(m-m')\le2dab^2n^{d-1}\le1/4$. So $e_{m'}=O_d(e_m)$ by Lemma~\ref{lem:majority}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}, lower bound]
Fix a direction and index centers on a line in this direction by $i\in\Z$. Put $A_i=Y_iZ_i$. The edge between $i$ and $i+1$ is violated exactly if $A_i\ne A_{i+1}$. Reversing all hidden signs in one view does not change the observations there, and it reverses $A_i$. Let $\sigma$ be a most likely value of $A_i$. By stationarity it is the same for all $i$.

Let $z_i$ be the vector of signs in the cube about $i$, let $S_i$ be its sum and $p$ its probability mass function. Define
\[
 W_i=\ind_{\{|S_i|\le1/b\}}\min\{1,p(-z_i)/p(z_i)\},\qquad V_i=W_i\,\ind_{\{A_i\ne\sigma\}},
\]
with $W_i=1$ if $b=0$. The law weighted by $W_i$ is invariant under reversal. So $\E V_i=\E W_i/2\asymp e_m$, because $\E W_i$ is twice the sum of the $a_j$ with $2j+1\le1/b$, and by Lemma~\ref{lem:majority} the terms with $j\le\min\{\sqrt m,1/b\}/16$ already have a sum of order $e_m$.

Let $1\le h<n$. Shifting the cube by $h$ replaces $k=hn^{d-1}$ signs. Given $S_i=s$ with $|s|\le1/b$, the departing signs are a sample without replacement, and the entering signs are independent of it with their original law. The conditional mean of $S_{i+h}$ is $(1-k/m)s+bk$. If $b>0$ and $b^2k\ge4$, this is larger than $1/b$ by at least $bk/2$. Hoeffding's inequalities for the two samples \cite{hoeffding} bound the conditional probability of $|S_{i+h}|\le1/b$ by $2e^{-b^2k/32}$. With a larger constant such a bound holds in all cases.

Put $T=\sum_{i=0}^{n-1}V_i$. Since $V_iV_{i+h}\le W_i\,\ind_{\{|S_{i+h}|\le1/b\}}$ and $W_i$ depends only on $S_i$,
\[
 \E T^2=O(ne_m)\Bigl(1+\sum_{h=1}^{n-1}e^{-cb^2hn^{d-1}}\Bigr)=O(ne_m/\lambda),\qquad\E T\asymp ne_m .
\]
By the Cauchy--Schwarz inequality $\PP(T>0)\ge c\,ne_m\lambda$. The view at $2n$ is independent of the views at $0,\dots,n-1$, and $A_{2n}=\sigma$ with probability at least $\frac12$. So with probability at least $c'ne_m\lambda$ the value of $A_i$ changes on one of the first $2n$ edges. Divide by $2n$ and average over the directions.
\end{proof}

\paragraph{A finite check.}
The script in the ancillary files enumerates all deterministic rules on windows of widths $1,3,5$ in dimension one for eight values of $b$. In these $24$ cases the least error of a deterministic rule divided by the right side of \eqref{eq:grid} is between $0.5$ and $1.093$. The enumeration does not include rules with private marks, which the proof covers.

\section{Open problems}
\begin{question}
In the exponential rows of Theorem~\ref{thm:path}, does $-r^{-1}\log D_r$ converge? Can the limit be computed from finite-state hypothesis testing and the probabilities of stretches without a certifying word? A first case is a pair of output permutations with a reset.
\end{question}
\begin{question}
What happens without finite memory? For example, let the source be a stationary renewal process with heavy-tailed gaps between resets. Even far from every reset the vertices may coordinate by inferring their position from the observed symbols. When is the error determined by the probability of a long gap divided by the radius?
\end{question}

\section*{AI disclosure}
Generative AI tools were used substantially in this work. The results, proofs and the script were developed with OpenAI Codex, working from research questions and directions given by the author. Anthropic's Claude Opus~5.6 checked the proofs and the cited statements, and edited the text into its present form, including the abstract and the introduction. The author takes full responsibility for the content. No AI tool is an author.

\end{document}